\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Sharp precision of a separated spectral-bin overlap from bounded relative boosts},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm d}
\newcommand{\E}{E_g}
\newcommand{\atanh}{\operatorname{atanh}}
\title{Sharp precision of a separated spectral-bin overlap\\ from bounded relative boosts}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A finite range of relative boosts probes a cross spectral measure through its Fourier transform. We quantify the limitation for one bin of a positive area operator under an explicit spectral envelope: two separated symmetric bands, fixed uniform diagonal measures, and normalized orthogonal vectors. With deterministic complex error at most $\delta$ per observation, the optimal worst-case bin error $R_\delta$ satisfies
$\log(1/R_\delta)\sim\atanh(g)\log(1/\delta)/\log\log(1/\delta)$, where $g\in(0,1)$ is the normalized half-gap. An explicit Legendre witness gives the lower bound even for the entire noisy boost window. An exact trigonometric implementation of a polynomial approximant attains the matching constant using finitely many predetermined tags. This result is conditional on the spectral envelope; realizability in a particular gravitational source algebra is not assumed or established.
\end{abstract}

\section{Observable and conditional spectral model}
In the null-cone quantization proposal of Chandrasekaran \cite{ch}, the relative-boost comparison at fixed incoming area $\mathcal A$ has the form
\begin{equation}
 \omega(a^\dagger\alpha_\eta(b))=
 \int\exp\!\left[\frac{i\eta(\mathcal A'-\mathcal A)}{8\pi G_N\hbar}\right]
 \langle a|P(\dd\mathcal A')|b\rangle_\omega ,
 \label{eq:physical}
\end{equation}
where $P$ is the area spectral measure (Eq.~(7.1) of Ref.~\cite{ch}). This suggests an inverse problem for intermediate-area overlaps. Exact Fourier inversion and stable inference from a bounded noisy window are different questions.

We specify a conditional model, rather than derive a class of gravitational states. Take fixed known $A_c>R>0$, $0<g<1$, $T>0$ and introduce
\[
 x=(\mathcal A'-A_c)/R,\qquad \E=[-1,-g]\cup[g,1],
 \qquad \dd\lambda(x)=\frac{\dd x}{2(1-g)}\quad (x\in\E).
\]
The area operator acts by multiplication by $A_c+Rx$ on the Hilbert space
$\mathcal H=L^2(\E,\lambda;\mathbb C^2)$. It is bounded, strictly positive, and self-adjoint; its spectral projections multiply by
$\mathbf 1_{\{A_c+Rx\in S\}}$ for a Borel area set $S$. Our admissible class, with equality understood almost everywhere, is
\[
 \mathcal F=\left\{ f:\E\longrightarrow\mathbb C\text{ measurable}:
 |f|\le 1,\quad \int f\,\dd\lambda=0\right\}.
\]
Using the inner product conjugate-linear in its first entry, set
\[
 a=(1,0),\qquad b_f=(f,\sqrt{1-|f|^2}).
\]
These are unit vectors and $\langle a,b_f\rangle=0$. Their diagonal area measures are both the pushforward of the same known probability $\lambda$. The cross area measure is the pushforward of $f\,\dd\lambda$. Its scalar values need not be positive; nevertheless each spectral projection is positive and the pointwise Gram matrix of the two vectors has eigenvalues $1\pm |f|$. Changing $f$ to $-f$ thus changes neither the underlying projection-valued measure nor either diagonal law.

The known phase in \eqref{eq:physical} arising from $A_c-\mathcal A$ is removed by multiplication by its unit-modulus inverse. In the dimensionless tag $t=\eta R/(8\pi G_N\hbar)$ the observations and target become
\begin{equation}
 Y_f(t)=\int_{\E}e^{itx}f(x)\,\dd\lambda(x),\qquad
 z(f)=\int_{\E} H(x) f(x)\,\dd\lambda(x),\qquad H=\mathbf 1_{[g,1]}.
 \label{eq:data}
\end{equation}
Each observation returns $Y_f(t)+e$ at a chosen $|t|\le T$, with arbitrary $|e|\le\delta$. Phase correction preserves this absolute complex error bound.

Let $R_\delta$ be the infimum over finite predetermined tag sets in $[-T,T]$ and all estimators of the supremum of the absolute error in $z(f)$, over $f\in\mathcal F$ and the allowed errors at all queried tags. The number of tags may depend on $\delta$. We assume no moment oracle and no statistical cancellation of noise.

\begin{theorem}\label{thm:main}
For each fixed $g\in(0,1)$ and $T>0$,
\[
 \lim_{\delta\downarrow0}
 \frac{\log(1/R_\delta)\,\log\log(1/\delta)}{\log(1/\delta)}
 =c_g:=\atanh(g)=\frac12\log\frac{1+g}{1-g}.
\]
The lower bound holds even for all tags in the noisy continuum $[-T,T]$. The upper bound uses $O(\log(1/\delta)/\log\log(1/\delta))$ actual predetermined tags. Constants may depend on $g,T$, which are fixed throughout.
\end{theorem}
We give an explicit witness and estimator. Neither the optimum approximant nor a regularity assumption on $f$ is required.

\section{Polynomial witnesses on separated bands}
Write $a_0=g^2$, $r=(1-g)/(1+g)$, and let $P_j$ be the Legendre polynomials normalized by $P_j(1)=1$. For an odd degree $n=2k-1$ ($k\ge1$), put
\[
 v(u)=\frac{2u-1-a_0}{1-a_0}.
\]
For $a_0\le u\le 1$, $v\in[-1,1]$ and
\[
 u=\frac{(1+g)^2}{4}(1+2rv+r^2).
\]
The Legendre generating formula
\[
 (1-2vw+w^2)^{-1/2}=\sum_{j=0}^\infty P_j(v)w^j
 \qquad (|w|<1)
\]
together with $|P_j(v)|\le 1$ on $[-1,1]$ gives an explicit approximant. For the latter bound, use the elementary integral
$P_j(v)=\pi^{-1}\int_0^\pi(v+i\sqrt{1-v^2}\cos\theta)^j\,\dd\theta$;
the integrand has modulus at most one. This integral follows by summing its generating series and using the integral of $(A+B\cos\theta)^{-1}$. At $w=-r$ the generating series converges uniformly. Since $2H(x)-1=\operatorname{sgn}(x)=x(x^2)^{-1/2}$ on $\E$, the polynomial
\begin{equation}
 p_n(x)=\frac12+\frac{x}{1+g}\sum_{j=0}^{k-1}(-r)^jP_j(v(x^2))
 \label{eq:poly}
\end{equation}
has degree at most $n$ and satisfies
\begin{equation}
 \|p_n-H\|_{L^\infty(\E)}\le \frac{r^k}{(1+g)(1-r)}.
 \label{eq:error}
\end{equation}
This is an exponential rate in $k$, or rate $c_g=-\tfrac12\log r$ in the original degree $n$.

For the reverse bound, define
\begin{equation}
 F_k(x)=\operatorname{sgn}(x) P_k(v(x^2))\qquad(x\in\E).
 \label{eq:witness}
\end{equation}
It obeys $|F_k|\le1$ and is odd. Hence every even moment vanishes, including its mean. For $j=0,\ldots,k-1$, changing variables $u=x^2$ gives
\[
 \int_{\E} x^{2j+1}F_k(x)\,\dd\lambda(x)
 =\frac{1}{2(1-g)}\int_{a_0}^1 u^j P_k(v(u))\,\dd u=0
\]
by Legendre orthogonality (also immediate from the Rodrigues formula below, integrating by parts $k$ times). This proves exact annihilation of every polynomial of degree at most $n$; in particular $F_k\in\mathcal F$.

The bin target does not vanish. By the same substitution,
\begin{equation}
 z(F_k)=\frac{1}{4(1-g)}\int_{a_0}^1 u^{-1/2}P_k(v(u))\,\dd u.
 \label{eq:bin}
\end{equation}
The shifted Rodrigues formula reads
\[
 P_k(v(u))=\frac{1}{k!(1-a_0)^k}
 \frac{\dd^k}{\dd u^k}\big[(u-a_0)^k(u-1)^k\big].
\]
Integrate by parts $k$ times in \eqref{eq:bin}. The two endpoint zeros of order $k$ remove all boundary terms. The $k$-th derivative of $u^{-1/2}$ is
$(-1)^k(1/2)_k u^{-k-1/2}$, with $(1/2)_k=\prod_{j=0}^{k-1}(j+1/2)$. Thus
\begin{equation}
 (-1)^k z(F_k)=\frac{d_k}{4(1-g)}
 \int_{a_0}^1 \frac{1}{\sqrt{u}}
 \left[\frac{(u-a_0)(1-u)}{(1-a_0)u}\right]^k\dd u,
 \qquad d_k=\frac{\binom{2k}{k}}{4^k}.
 \label{eq:positive}
\end{equation}
The bracket lies in $[0,r]$, and reaches $r$ precisely at $u=g$; indeed,
\[
 r-\frac{(u-a_0)(1-u)}{(1-a_0)u}=\frac{(u-g)^2}{(1-a_0)u}.
\]
The maximum is interior. Any fixed small neighborhood of it gives a lower bound $C(g,\varepsilon)(r-\varepsilon)^k$ on the integral for $0<\varepsilon<r$, while the entire integral is bounded above by $r^k\int_{a_0}^1 u^{-1/2}\dd u$. Also $1/(2k+1)\le d_k\le1$, since the middle binomial coefficient is maximal. Consequently,
\begin{equation}
 \lim_{k\to\infty}|z(F_k)|^{1/k}=r,\qquad
 \lim_{n=2k-1\to\infty}\frac{-\log|z(F_k)|}{n}=c_g.
 \label{eq:asymptotic}
\end{equation}
In particular, \eqref{eq:witness} witnesses the same exponential order as the upper approximation, with no existence argument for a dual extremizer.

\section{Indistinguishability in the full boost window}
The vectors $b_{F_k}$ and $b_{-F_k}$ belong to the frozen envelope, including the exact marginal and orthogonality constraints. By the vanishing moments through $n=2k-1$ and the exponential Taylor remainder,
\begin{equation}
 \sup_{|t|\le T}|Y_{\pm F_k}(t)|\le e^T\frac{T^{n+1}}{(n+1)!}.
 \label{eq:tail}
\end{equation}
Put $L=\log(1/\delta)$ and fix $0<\epsilon<1$. Choose the smallest positive odd $n$ not less than $(1+\epsilon)L/\log L$. The logarithm of the bound in \eqref{eq:tail} is
$-n\log n+O_T(n)=-(1+\epsilon+o(1))L$, hence the bound is at most $\delta$ for all sufficiently small $\delta$.

The entire zero transcript is therefore admissible for both worlds. For any estimator output $w\in\mathbb C$, the maximum of $|w-z(F_k)|$ and $|w+z(F_k)|$ is at least $|z(F_k)|$. This applies independently of the choice of tags, even if the noisy continuum is observed or the tags are selected adaptively. For randomized expected absolute loss, the sum of the two expected errors under the common zero transcript is at least $2|z(F_k)|$, so at least one fixed world has expected error no smaller than $|z(F_k)|$. It follows from \eqref{eq:asymptotic} that
\begin{equation}
 \limsup_{\delta\downarrow0}\frac{\log(1/R_\delta)\log L}{L}
 \le (1+\epsilon)c_g.
 \label{eq:limsup}
\end{equation}

\section{Attaining the rate with actual tags}
An approximation in powers of $x$ does not directly specify available boost measurements. To implement \eqref{eq:poly}, choose the largest odd $n\le(1-\epsilon)L/\log L$ (eventually positive) and define
\[
 h=\frac{\min(T,\pi/4)}{n},\qquad s_h(x)=\frac{\sin(hx)}{\sin h}.
\]
The function $s_h$ is odd and increasing on $[-1,1]$. Concavity of sine on $[0,h]$ gives $s_h(x)\ge x$ for $0\le x\le1$, and $s_h(1)=1$. Hence $s_h(\E)\subset\E$ and $H(s_h(x))=H(x)$ on $\E$ exactly. The bound \eqref{eq:error} is unchanged for $p_n\circ s_h$.

We control noise amplification using the sum of absolute monomial coefficients, denoted $\|\cdot\|_{\rm c}$, a submultiplicative norm. For $V(x)=v(x^2)$,
$\|V\|_{\rm c}=C=(3+a_0)/(1-a_0)$. The Legendre recurrence
\[
 (j+1)P_{j+1}(V)=(2j+1)V P_j(V)-jP_{j-1}(V)
\]
implies by induction from $P_0=1$, $P_1(V)=V$ that
$\|P_j(V)\|_{\rm c}\le (2C+1)^j$. Formula \eqref{eq:poly} then yields $\|p_n\|_{\rm c}\le \exp(O_g(n))$.
The exact Laurent expansion of $p_n(s_h(x))$ is
\[
 p_n(s_h(x))=\sum_{j=-n}^{n}\beta_j e^{ijhx},
 \qquad s_h(x)=\frac{e^{ihx}-e^{-ihx}}{2i\sin h}.
\]
The norm of the Laurent coefficients of $s_h^d$ is $(\sin h)^{-d}$ by the binomial formula. Since $\sin h\ge 2h/\pi$ and $\sin h\le1$,
\begin{equation}
 \sum_{j=-n}^{n}|\beta_j|\le
 \|p_n\|_{\rm c}(\sin h)^{-n}\le\exp(n\log n+O_{g,T}(n)).
 \label{eq:cost}
\end{equation}
The actual tags $jh$ lie in the allowed interval and are predetermined. Use the estimator $\widehat z=\sum_{j=-n}^{n}\beta_j\widetilde Y(jh)$, with $\widetilde Y$ denoting the noisy data. The known exact zero mean may also supply the zero tag. For every admissible complex $f$ and every error vector,
\[
 |\widehat z-z(f)|\le\frac{r^k}{(1+g)(1-r)}
 +\delta\exp(n\log n+O_{g,T}(n)).
\]
The second term is at most $e^{-\epsilon L/2}$ eventually, and the first has logarithm $-c_g n+O_g(1)$. There are at most $2n+1$ actual tags. Thus
\[
 \liminf_{\delta\downarrow0}\frac{\log(1/R_\delta)\log L}{L}
 \ge (1-\epsilon)c_g.
\]
The lower bound also ensures positive risk at small positive $\delta$. Taking $\epsilon\downarrow0$ after the limits and using \eqref{eq:limsup} proves Theorem~\ref{thm:main}. The optimal continuum risk has the same leading constant because it is bounded above by the finite-design risk and below by the same indistinguishable pair.

\section{Relation to prior work and scope}
Eremenko and Yuditskii \cite{ey1} give the exact asymptotics of best uniform sign approximation on two symmetric intervals: the degree-$2m+1$ error is asymptotic to $(1-g)/\sqrt{\pi g}$ times $m^{-1/2}r^m$. Their extension \cite{ey2} treats arbitrary disjoint intervals, including the symmetric exponent $\tfrac12\log((1+g)/(1-g))$ (Eq.~(8.2) after rescaling). These classical polynomial approximation results are not new here. The explicit bounded moment-null witness and the trigonometric implementation above allow the sharp leading constant to be proved directly for the specified bin inference problem. Isaev and Novikov \cite{in} study stability and reconstruction of sufficiently regular compactly supported functions from bounded Fourier data; their Theorem~3.1 uses continuation with a Sobolev-tail bound. Here no Sobolev prior on the density is imposed, the target is a single separated-bin functional, and the deterministic tag count is finite.

The theorem is for fixed $g,T$ and the specified common uniform spectral law. It does not assert a shrinking-gap law or a statistical shot budget. The lower bound genuinely preserves normalization, orthogonality and the two known marginals, but the vectors constructed in the multiplication representation need not be attainable by source insertions in a particular theory of gravity. To transfer this obstruction to the gravitational comparison in \eqref{eq:physical} requires an additional realization result compatible with its physical algebra, spectral constraints, matching and gluing. The uniqueness of a pure extension of the gravitational state is therefore not decided by Theorem~\ref{thm:main}.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\section*{Reproducibility}
The original exact diagnostics and independent research records are retained in the author's research archive. The mathematical proof and its limits are fully stated here.

\end{document}